\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Contractions on transitive Banach spaces and rank-one perturbations of scalars},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\spn}{span}
\newcommand{\K}{\mathcal K}
\newcommand{\A}{\mathcal A}
\newcommand{\ee}{\mathrm e}
\newcommand{\clspan}{\overline{\operatorname{span}}}
\newcommand{\field}{\mathbb F}

\begin{document}

\title[Contractions on transitive Banach spaces]{Contractions on transitive Banach spaces and rank-one perturbations of scalars}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 27, 2026}
\thanks{\textbf{AI disclosure.} OpenAI Codex generated this entire paper under the contributor's supervision, including the mathematical arguments, all proofs and the \LaTeX{} source.
It also carried out the literature search and proof checks.}

\begin{abstract}
    Let $X$ be a separable transitive Banach space.
    We prove that $X$ is isomorphic to a Hilbert space if and only if, from a single unit vector, linear contractions $T$ with $\|I-T\|_{\mathrm e}<1$ reach a nonmeagre subset of the unit sphere.
    Here $\|\cdot\|_{\mathrm e}$ denotes the essential norm.
    Otherwise, for each fixed source and a residual set of targets the identity has distance one from the closed linear span of the corresponding contractions and the compact operators.
    This remains true after restricting to a subspace of finite codimension and passing to a quotient by a finite-dimensional subspace.
    In arbitrary Banach spaces we characterize two-sided quadratic bounds for the second differences of the squared norm by contractions of the form $\lambda I+R$ with $\operatorname{rank}R=1$ and one fixed $0<\lambda<1$.
    Such scales can be chosen arbitrarily close to one precisely for inner product norms.
    We also obtain a quadratic lower bound on every finite-dimensional subspace of a reflexive separable transitive space.
\end{abstract}

\maketitle

\section{Introduction}

A Banach space $X$ is \emph{transitive} if its group of surjective linear isometries acts transitively on the unit sphere $S_X$.
Mazur's rotation problem asks whether every separable transitive Banach space is linearly isometric to a Hilbert space (see \cite{CFR}).
We study the isomorphic conclusion by asking how much a linear contraction taking one unit vector to another has to move the rest of the space.

Throughout, $X$ is a nonzero real or complex Banach space, and all operators are bounded and linear over its scalar field $\field$.
Write $B_X$ for its closed unit ball and put
$$
    \A(x,y)=\{T\in\mathcal L(X):\|T\|\le1,\ Tx=y\}
    \qquad(x,y\in S_X).
$$
The essential norm $\|L\|_{\ee}$ is the distance from $L$ to the compact operators $\K(X)$.
Category on a sphere always refers to its norm topology.

For any $x,y\in S_X$ a rank-one contraction takes $x$ to $y$.
In infinite dimension its distance from the identity in the essential norm is exactly one.
Our first result describes the effect of crossing this threshold.

\begin{theorem}\label{main}
    Let $X$ be separable and transitive.
    The following assertions are equivalent.
    \begin{enumerate}
        \item[\rm (i)] $X$ is linearly isomorphic to a Hilbert space.
        \item[\rm (ii)] For some $x\in S_X$ the set
        $$
            \{y\in S_X:\ \|I-T\|_{\ee}<1\text{ for some }T\in\A(x,y)\}
        $$
        is nonmeagre in $S_X$.
        \item[\rm (iii)] There is a $\lambda\in(0,1)$ such that for every $x,y\in S_X$ some $T\in\A(x,y)$ satisfies $\rank(T-\lambda I)=1$.
    \end{enumerate}
\end{theorem}

In (ii) one may insist on invertibility and a uniform bound on the inverses of the chosen operators, as will follow from Proposition~\ref{inverses}.
No reflexivity assumption is needed.
For the non-strict inequality one can simply take $Tz=f(z)y$ with $f\in S_{X^*}$ and $f(x)=1$.

Here is a stronger form of the obstruction in Theorem~\ref{main}.
For a subspace $F$ let $Q_F:X\to X/F$ be the quotient map.
Subspaces in the paper are closed unless otherwise specified.

\begin{theorem}\label{generic}
    Suppose that $X$ is separable, transitive and not isomorphic to a Hilbert space.
    For each $x\in S_X$ there is a residual set of $y\in S_X$ such that
    \begin{equation}\label{separation}
        \big\|Q_F(I-L)|_E\big\|\ge1
    \end{equation}
    whenever $E$ has finite codimension in $X$, $F$ is finite-dimensional and
    $$
        L\in\clspan\big(\A(x,y)\cup\K(X)\big).
    $$
\end{theorem}

The closure here and below is in operator norm.
In particular, for such $y$ the distance from the identity to this entire subspace of operators is exactly one.
The same $y$ work for all the choices in \eqref{separation}.

To state the result behind (iii), let
$$
    q(z)=\tfrac12\|z\|^2,\qquad
    \Delta_h q(z)=q(z+h)+q(z-h)-2q(z).
$$
We use the same notation on any Banach space, writing $q_*$ on the dual.

\begin{theorem}\label{rank}
    For an arbitrary Banach space $X$ the following are equivalent.
    \begin{enumerate}
        \item[\rm (a)] There are $c,C>0$ such that
        \begin{equation}\label{quadratic}
            c\|h\|^2\le\Delta_h q(z)\le C\|h\|^2
            \qquad(z,h\in X).
        \end{equation}
        \item[\rm (b)] Condition \textup{(iii)} of Theorem~\ref{main} holds.
        \item[\rm (c)] There are $\delta>0$ and $0<a\le b<1$ such that for every $x,y\in S_X$ with $\|x-y\|<\delta$ some $T\in\A(x,y)$ satisfies
        $$
            \rank(T-\lambda I)=1\quad\text{for some }\lambda\in[a,b].
        $$
    \end{enumerate}
    These conditions imply that $X$ is isomorphic to a Hilbert space.
\end{theorem}

The last conclusion alone does not imply \eqref{quadratic} for the given norm, as the plane $\ell_4^2$ shows.
For transitive norms the converse follows by moving the base point of a second difference arbitrarily close to the two extremal levels of an equivalent Hilbert norm.

\subsection*{Related results}
Becerra Guerrero and Rodr\'iguez Palacios considered contractions taking $x$ to $y$ with $\|I-T\|\le\varepsilon$ for all sufficiently close pairs $x,y$ and a fixed $\varepsilon<1$.
They obtained uniform convexity, uniform smoothness and the corresponding property of the dual \cite[Definition~2.1, Theorems~3.11 and~3.14]{BR}.
The recent preprint \cite[Theorem~A]{Hamad} gives \eqref{quadratic} under that hypothesis without transitivity.
It also gives boundedly semitransitive renormings of $L_p[0,1]$ for $1<p<\infty$ \cite[Theorem~C]{Hamad}.
Condition (ii) of Theorem~\ref{main} involves the essential norm at one source point, with no common displacement bound below one.
We use transitivity to handle the directions on which a compact perturbation might affect the estimate.

For real spaces Cabello S\'anchez \cite[Corollary~3.3]{Wheeling} proved that every finite-dimensional $1$-complemented subspace of a separable transitive space has moduli of convexity and smoothness of power type two.
In the reflexive case we obtain the lower estimate in \eqref{quadratic} on each finite-dimensional subspace, without a projection (Corollary~\ref{sections}).
The constant can depend on the subspace.
For almost transitive Hilbert space renormings, the bi-Lipschitz continuity of the duality map is known \cite[Theorem~3.8]{Wheeling}.

The proof of Theorem~\ref{rank} uses the geometry of two-dimensional subspaces.
For earlier results see the finite-dimensional characterization of bounded semitransitivity in \cite[Proposition~3.1]{Dynamics} and the hypothesis on two-dimensional subspaces and quotients in \cite[Proposition~3.5]{Micro}.
In the proof of Theorem~B in \cite[p.~6]{Hamad} a contraction between nearby points is obtained by mapping one tangent hyperplane into the other and rescaling.
The formula there gives a perturbation of a scalar of rank at most two.
Our rank-one condition forces the operator to preserve the span of the given pair.

The scalar in (iii) is important.
The preprint \cite[Theorems~1.1 and~1.2]{Tcaciuc} treats contractions differing compactly from the identity in almost transitive spaces and obtains an isometric conclusion for a nonzero difference.
See also \cite{Projections} for projections of finite codimension.
In our construction $\lambda$ is fixed strictly below one even for pairs arbitrarily close to one another.
Proposition~\ref{limit} identifies exactly when it can be taken arbitrarily close to one.

The proof of Theorem~\ref{generic} starts from failure of an upper quadratic estimate.
This produces small increments above a supporting plane in the dual.
We average second differences in the original space to control all contractions with the same source and target simultaneously.
The Borsuk--Ulam theorem then allows us to impose the two finite-dimensional constraints in \eqref{separation}.

\section{Rank-one perturbations of a scalar}

For $z\in X$ write $J(z)$ for a functional with
$$
    \|J(z)\|=\|z\|,\qquad J(z)(z)=\|z\|^2.
$$
This notation will be used as a map only when the functional is unique.
When $X$ is complex we use complex-linear functionals and take real parts in supporting inequalities.
For any choice of $J(z)$ the quantity
$$
    D(z+h,z)=q(z+h)-q(z)-\operatorname{Re}J(z)(h)
$$
is nonnegative.
Under \eqref{quadratic} one has
\begin{equation}\label{support}
    \frac c4\|h\|^2\le D(z+h,z)\le C\|h\|^2.
\end{equation}
Indeed, the upper bound follows by adding $D(z-h,z)$.
For the lower bound apply \eqref{quadratic} at $z+h/2$ with increment $h/2$, and use the supporting inequality at $z$.
In particular the upper bound alone implies uniqueness of $J(z)$ by taking directional derivatives.

\begin{proof}[Proof of Theorem~\ref{rank}, \textup{(a)} $\Rightarrow$ \textup{(b)}]
    Choose $0<\lambda<1$ so small that
    \begin{equation}\label{size}
        C\left(\frac{2\lambda}{1-\lambda}\right)^2\le\frac c4.
    \end{equation}
    For $x,y\in S_X$ put
    \begin{equation}\label{formula}
        f=\frac{J(x)-\lambda J(y)}{1-\lambda J(y)(x)},\qquad
        T=\lambda I+(y-\lambda x)\otimes f,
    \end{equation}
    where $(w\otimes f)z=f(z)w$.
    The denominator has modulus at least $1-\lambda$.
    Direct substitution gives
    $$
        f(x)=1,\qquad Tx=y,\qquad T^*J(y)=J(x).
    $$
    Thus $T$ takes $\ker J(x)$ into $\ker J(y)$, and for $h\in\ker J(x)$
    $$
        \|Th\|\le\lambda\|h\|+
        \frac{\lambda(1+\lambda)}{1-\lambda}\|h\|
        =\frac{2\lambda}{1-\lambda}\|h\|.
    $$
    Write $z=tx+h$, where $t=J(x)(z)$.
    Since $J(tw)=\overline t J(w)$, both linear terms in the application of \eqref{support} below vanish.
    $$
        q(Tz)=q(ty+Th)
        \le \tfrac12|t|^2+C\|Th\|^2
        \le \tfrac12|t|^2+\tfrac c4\|h\|^2\le q(z).
    $$
    Finally $y-\lambda x\ne0$, so $T-\lambda I$ has rank one.
\end{proof}

Clearly (b) implies (c).
We give the converse with uniform constants on planes.
Here bounded semitransitivity with bound $M$ means that each ordered pair of unit vectors can be joined by an invertible contraction whose inverse has norm at most $M$.

\begin{lemma}\label{planes}
    Under \textup{(c)}, every subspace of $X$ is boundedly semitransitive with the same bound.
\end{lemma}

\begin{proof}
    Take a close pair $x,y$ in the unit sphere of the subspace.
    Since $(T-\lambda I)x=y-\lambda x\ne0$, its range is spanned by $y-\lambda x$.
    Consequently
    $$
        T=\lambda I+(y-\lambda x)\otimes f,\qquad
        f(x)=1,\qquad \|f\|\le B:=\frac{1+b}{1-b}.
    $$
    For $\|x-y\|<d:=\min\{\delta,1/(2B)\}$ we have $|f(y)|>1/2$.
    The formula
    \begin{equation}\label{inv}
        T^{-1}z=\lambda^{-1}
        \left(z-\frac{f(z)}{f(y)}(y-\lambda x)\right)
    \end{equation}
    shows that both operators preserve the subspace and that $\|T^{-1}\|\le a^{-1}(1+2B(1+b))$.

    To join arbitrary unit vectors $x,y$, take $g\in S_{X^*}$ with $g(x)=1$ and choose a sign $\eta$ so that $\operatorname{Re}g(\eta y)\ge0$.
    For $0\le t\le1$ let $w_t=(1-t)x+t\eta y$.
    Then $\|w_t\|\ge\max\{1-t,2t-1\}\ge1/3$, so the normalized path is $12$-Lipschitz.
    Divide it into $N>12/d$ equal parameter intervals and compose the resulting contractions, followed by $\eta I$.
    This standard chaining argument (cf. \cite[\S2]{Hamad}) gives the required bound independently of the subspace.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rank}, \textup{(c)} $\Rightarrow$ \textup{(a)}]
    Let $E$ be a nonzero subspace of dimension at most two and let $M$ be the bound in Lemma~\ref{planes}.
    Choose a Euclidean norm $|\cdot|$ on $E$ with
    $$
        m\|z\|\le |z|\le L\|z\|,\qquad L/m\le2,
    $$
    taking $m,L$ to be the extrema on $S_E$.
    For instance take the Euclidean coordinate norm in an Auerbach basis.
    Such a basis is obtained by maximizing the absolute determinant of a tuple of vectors in $B_E$.
    Replacing one vector at a time gives norm one for each coordinate functional.

    At a minimizing point $u$ and a maximizing point $v$ the parallelogram identity gives
    $$
        \Delta_h q(u)\le |h|^2/m^2,\qquad
        \Delta_h q(v)\ge |h|^2/L^2 .
    $$
    For $z\in S_E$ choose contractions $A,B$ on $E$ with $Au=z$, $Bz=v$ and both inverse norms at most $M$.
    Since the norm is preserved at the base points,
    $$
        (2M)^{-2}\|h\|^2
        \le\Delta_{Bh}q(v)\le\Delta_h q(z)
        \le\Delta_{A^{-1}h}q(u)\le(2M)^2\|h\|^2 .
    $$
    Now use homogeneity and take $E=\spn\{z,h\}$.
    The estimate at $z=0$ is immediate.
\end{proof}

Thus \eqref{quadratic} is also equivalent to bounded semitransitivity of all planes with a common bound, by Lemma~\ref{planes} and the preceding proof.

\begin{lemma}\label{Hilbert}
    Condition \eqref{quadratic} implies that $X$ is isomorphic to a Hilbert space.
    The converse holds if $X$ is transitive.
\end{lemma}

\begin{proof}
    On a finite-dimensional real subspace $E$ of the underlying real space convolve $q|_E$ with a smooth compactly supported probability density.
    The inequalities in \eqref{quadratic} pass to the convolution by integration.
    Taking second derivatives at the origin gives a real inner product $B_E$ with
    $$
        c\|h\|^2\le B_E(h,h)\le C\|h\|^2.
    $$
    Take an ultralimit of $B_E(u,v)$ along an ultrafilter containing the set of superspaces of each finite-dimensional subspace, assigning value zero when $u$ or $v$ is outside $E$.
    The finite intersection property gives the ultrafilter, and Cauchy--Schwarz gives boundedness.
    Bilinearity, symmetry and the estimates pass to the limit by working on subspaces containing the finitely many vectors in question.
    In the complex case replace the resulting form $B$ by $(B(u,v)+B(iu,iv))/2$.
    The associated norm is invariant under multiplication by $i$ and comes from a complex inner product by polarization.

    Conversely, suppose $X$ is transitive and $|\cdot|$ is an equivalent Hilbert norm.
    Take its infimum $m>0$ and supremum $L<\infty$ on $S_X$.
    For $z\in S_X$ and any surjective linear isometry $U$ of $X$ we have
    $$
        \frac{|Uz|^2+|Uh|^2}{L^2}
        \le q(z+h)+q(z-h)\le
        \frac{|Uz|^2+|Uh|^2}{m^2}.
    $$
    In the left inequality let $|Uz|$ tend to $L$, and in the right one let it tend to $m$.
    This gives \eqref{quadratic} with $c=m^2/L^2$ and $C=L^2/m^2$.
\end{proof}

The next two facts distinguish the role of invertibility from that of the scale $\lambda$.

\begin{proposition}\label{inverses}
    Under \eqref{quadratic} any two distinct scales $\lambda_1,\lambda_2$ satisfying \eqref{size} in $(0,1)$ suffice to join every pair by invertible contractions of the form \eqref{formula} with uniformly bounded inverses.
    In dimension at least two a single fixed scale in $(0,1)$ cannot do this for all pairs.
\end{proposition}

\begin{proof}
    In \eqref{formula} we have
    $$
        f(y)=\frac{J(x)(y)-\lambda}{1-\lambda J(y)(x)} .
    $$
    For at least one choice $|f(y)|\ge|\lambda_1-\lambda_2|/4$.
    The uniform bound follows from \eqref{inv} and $\|f\|\le(1+\lambda)/(1-\lambda)$.
    Conversely any contraction taking $x$ to $y$ satisfies $T^*J(y)=J(x)$ by uniqueness.
    Thus the rank-one condition forces \eqref{formula}.
    In dimension at least two, fix $x$ and choose $y\in S_X$ with $J(x)(y)=\lambda$ by normalizing the segment from $x$ to a unit vector in $\ker J(x)$.
    Then $f(y)=0$ and $T(y-\lambda x)=0$.
\end{proof}

\begin{proposition}\label{limit}
    The given norm is induced by an inner product if and only if the scales in Theorem~\ref{rank}\textup{(b)} can be chosen arbitrarily close to one.
    More precisely, for each admissible $\lambda$ and $x,y\in S_X$, writing $a=J(x)(y)$ and $b=J(y)(x)$, we have
    \begin{equation}\label{asymmetry}
        4\lambda|a-\overline b|
        \le (1-\lambda^2)(2-|a|^2-|b|^2).
    \end{equation}
\end{proposition}

\begin{proof}
    For a Hilbert norm the restriction of \eqref{formula} to $x^\perp$ can be estimated directly.
    If $h\perp x$, then $Th\perp y$ and
    $$
        Th=\lambda\big(h-f(h)x\big)+f(h)y.
    $$
    Hence
    $$
        \|Th\|^2+|f(h)|^2=\lambda^2(\|h\|^2+|f(h)|^2)
    $$
    and $T$ is contractive for every $\lambda\in(0,1)$.

    Conversely, if $\lambda$ is admissible, Theorem~\ref{rank} gives uniqueness of $J$, so \eqref{formula} is forced.
    Since $T(y-\lambda x)=f(y)(y-\lambda x)$, contractivity gives $|a-\lambda|\le |1-\lambda b|$.
    Replacing $y$ by $\omega y$ for each scalar $\omega$ of modulus one and squaring gives
    $$
        2\lambda\operatorname{Re}\big(\omega(\overline b-a)\big)
        \le 1-\lambda^2-|a|^2+\lambda^2|b|^2.
    $$
    Maximize over $\omega$ and add the resulting inequality with $x,y$ interchanged to get \eqref{asymmetry}.
    If admissible scales tend to one, then $J(x)(y)=\overline{J(y)(x)}$.
    By homogeneity this holds for all vectors, so $(x,y)\mapsto J(x)(y)$ is an inner product.
\end{proof}

\section{Small increments in the dual}

The rest of the proof concerns separable transitive spaces.
We first show that if the squared dual norm has a small increment above a supporting plane, then the direction of that increment must escape every fixed evaluation on $X$.
In this argument the support points in $X$ are given, so we do not need reflexivity.

\begin{lemma}\label{line}
    Suppose $x\in S_X$, $f\in S_{X^*}$, $f(x)=1$, $k\in S_{X^*}$ and $t,\varepsilon>0$ satisfy
    \begin{equation}\label{flat}
        q_*(f+tk)-q_*(f)-t\operatorname{Re}k(x)\le\varepsilon t^2.
    \end{equation}
    Put $\sigma=t\sqrt\varepsilon$.
    For $v\in S_X$ and $z\ne0$ define
    $$
        H_v(z)=\frac{\Delta_{\sigma v}q(z)+\|z\|^2\varepsilon t^2}
                      {\|z\|\sigma t}.
    $$
    For every $T\in\A(z/\|z\|,x)$ one has
    \begin{equation}\label{control}
        |\operatorname{Re} k(Tv)|\le H_v(z).
    \end{equation}
    If $\sigma\le1$ and $r_0\le\|w+sv\|\le R$ on an interval $[a,b]$ of length $\ell>0$, with $r_0>0$, then
    \begin{equation}\label{average}
        \frac1\ell\int_a^b H_v(w+sv)\,ds
        \le \frac{2(R+1)+\ell R^2}{r_0\ell}\sqrt\varepsilon .
    \end{equation}
\end{lemma}

\begin{proof}
    Write $r=\|z\|$, so $Tz=rx$.
    For either sign apply $q(u)+q_*(g)\ge\operatorname{Re}g(u)$ to
    $$
        (u,g)=\big(T(z\pm\sigma v),r(f+tk)\big),
        \qquad
        (u,g)=\big(T(z\mp\sigma v),rf\big).
    $$
    Add, use contractivity and subtract $2q(z)$.
    The terms involving $f(Tv)$ cancel and \eqref{flat} gives
    $$
        \Delta_{\sigma v}q(z)\ge
        \pm r\sigma t\operatorname{Re}k(Tv)-r^2\varepsilon t^2 .
    $$
    This proves \eqref{control}.
    For $\phi(s)=q(w+sv)$ we have
    $$
        \int_a^b\Delta_{\sigma v}q(w+sv)\,ds
        =\int_0^\sigma
        \big(\phi(b+u)-\phi(b-u)-\phi(a+u)+\phi(a-u)\big)\,du.
    $$
    On the enlarged interval $\phi$ is $(R+1)$-Lipschitz.
    Thus the integral on the left is at most $2(R+1)\sigma^2$.
    Substitution gives \eqref{average}.
\end{proof}

All the majorants are continuous away from zero.
In particular, no measurable choice of $T$ will be required.

\begin{lemma}\label{escape}
    Let $X$ be separable and transitive.
    Suppose \eqref{flat} holds for $x_n,f_n,k_n,t_n,\varepsilon_n$ in place of $x,f,k,t,\varepsilon$, where $x_n\to x\in S_X$, the $t_n$ are bounded and $\varepsilon_n\to0$.
    Then $k_n\to0$ in the weak$^*$ topology of $X^*$.
\end{lemma}

\begin{proof}
    Otherwise there are $v\in S_X$ and $\eta>0$ such that, after passing to a subsequence and replacing $v$ by $iv$ if necessary,
    $|\operatorname{Re}k_n(v)|\ge\eta$ for all $n$.
    In the strong operator topology the group $G$ of surjective linear isometries of $X$ is Polish and the orbit map $U\mapsto Ux$ is open by Effros' theorem (see \cite[p.~414]{CFR}).
    For complex $X$ we use the group of complex-linear isometries, a closed subgroup of the real isometry group.
    It follows that for every $y$ in a neighbourhood of $x$ on the sphere one can choose $U_y\in G$ with
    $$
        U_yx=y,\qquad \|U_yv-v\|<\eta/4.
    $$
    For $n$ large and all such $y$, $T=U_{x_n}U_y^{-1}$ sends $y$ to $x_n$ and $\|Tv-v\|<\eta/2$.
    Choose a fixed segment $x+sv$, $|s|\le d$, $0<d<1/2$, whose normalized points belong to this neighbourhood.
    By \eqref{control} the corresponding majorant is at least $\eta/2$ on the whole segment.
    This contradicts \eqref{average}.
\end{proof}

\begin{corollary}\label{smooth}
    Every separable transitive space $X$ is smooth.
    If it is reflexive, then $X^*$ is separable and transitive, and $J:S_X\to S_{X^*}$ is a homeomorphism.
\end{corollary}

\begin{proof}
    The smoothness assertion is classical (see \cite[p.~432]{CFR}).
    It follows also from Lemma~\ref{escape}, since two distinct norming functionals $f,g$ at $x$ would give constant data $tk=g-f$ in \eqref{flat} with left side zero.
    In the reflexive case $X^*$ is separable and every functional attains its norm on $B_X$.
    Thus $J$ maps the sphere onto the dual sphere.
    The identity
    \begin{equation}\label{covariance}
        J(Ux)=(U^{-1})^*J(x)\qquad(U\in G)
    \end{equation}
    proves transitivity of $X^*$, and smoothness of $X^*$ gives injectivity of $J$.
    By uniqueness and weak$^*$ compactness, $J$ is continuous from the norm topology to the weak$^*$ topology.
    Cover $S_{X^*}$ by countably many closed balls of radius $\varepsilon$.
    Their inverse images are closed in $S_X$, so one contains a nonempty open set.
    By \eqref{covariance} every point has a neighbourhood on which the oscillation of $J$ is at most $2\varepsilon$.
    The same argument applies to the duality map of $X^*$, which is the inverse on the sphere.
\end{proof}

\begin{corollary}\label{sections}
    Let $X$ be reflexive, separable and transitive.
    If $z_n\to z\ne0$, $0\ne h_n\to0$ and
    $$
        D(z_n+h_n,z_n)=o(\|h_n\|^2),
    $$
    then $h_n/\|h_n\|\to0$ weakly.
    For each finite-dimensional subspace $E$ of $X$ there exists $c_E>0$ such that
    \begin{equation}\label{sectionbound}
        D(w,z)\ge c_E\|w-z\|^2\qquad (z,w\in E).
    \end{equation}
    Both conclusions hold also for $X^*$.
\end{corollary}

\begin{proof}
    Apply Lemma~\ref{escape} to $X^*$ with base points $J(z_n/\|z_n\|)$, norming functionals $z_n/\|z_n\|$ and increments $h_n/\|z_n\|$ in $X^{**}$.
    Corollary~\ref{smooth} gives convergence of the base points.
    By homogeneity the left side in \eqref{flat} divided by $t_n^2$ is precisely $D(z_n+h_n,z_n)/\|h_n\|^2$.
    This gives the first assertion.

    If \eqref{sectionbound} fails, choose distinct $z_n,w_n\in E$ with the corresponding ratios tending to zero.
    By scaling assume $\max\{\|z_n\|,\|w_n\|\}=1$ and pass to limits in $E$.
    The limiting deficit is zero.
    Indeed $J$ is continuous, also at zero.
    Smoothness of the dual gives strict convexity of $X$, so the limits coincide and have norm one.
    The first assertion applied to $h_n=w_n-z_n$ contradicts finite dimensionality.
    Apply the same proof to $X^*$.
\end{proof}

For example, neither space contains a linear isometric copy of $\ell_p^2$ for $2<p<\infty$.
Indeed at the first coordinate vector the increment in the second coordinate has deficit $\big((1+|t|^p)^{2/p}-1\big)/2=o(t^2)$.
By duality neither space has an isometric quotient $\ell_p^2$ for $1<p<2$.
The constant in \eqref{sectionbound} is attached to the particular subspace.

\section{A residual set of source points}

We now fix a target $x$ and vary the source $y$.
Suppose that $X$ is separable and transitive and that no constant $C$ gives the upper bound in \eqref{quadratic}.
We will prove \eqref{separation} for $\A(y,x)$ for a residual set of $y$.
The order of the two arguments will be addressed in the last section.

\begin{lemma}\label{witness}
    For every $x\in S_X$ there are data as in \eqref{flat} with $f=J(x)$, $0<t_n\le3$, $\varepsilon_n\to0$ and a weak$^*$ null sequence $(k_n)$ of unit functionals.
\end{lemma}

\begin{proof}
    Homogeneity and transitivity make $\Delta_h q(x)/\|h\|^2$ unbounded even with $x$ fixed.
    Since $\Delta_h q(x)\le 2\|h\|+\|h\|^2$, we may choose $0\ne h_n\to0$ with $\|h_n\|<1$ and, after a possible change of sign,
    $$
        D(x+h_n,x)/\|h_n\|^2\to\infty .
    $$
    Set $g_n=J(x+h_n)-J(x)$.
    Equality in the supporting relations at the two points gives
    \begin{align*}
        D(x+h_n,x)&+q_*(f+g_n)-q_*(f)-\operatorname{Re}g_n(x)\\
            &=\operatorname{Re}g_n(h_n)\le\|g_n\|\|h_n\|.
    \end{align*}
    The two deficits on the left are nonnegative.
    Thus $t_n=\|g_n\|\le3$ satisfies $t_n/\|h_n\|\to\infty$.
    Discarding finitely many terms, put $k_n=g_n/t_n$ and $\varepsilon_n=\|h_n\|/t_n$.
    Now \eqref{flat} holds, so Lemma~\ref{escape} applies.
\end{proof}

We will test several of these functionals on a finite set of vectors at once.
The number of vectors needed can be bounded before we choose the functionals.

\begin{lemma}\label{block}
    Given an integer $m\ge2$ and $\varepsilon>0$, one can choose $m$ of the functionals in Lemma~\ref{witness}, denoted by $k_1,\ldots,k_m$ with indices relabelled, such that \eqref{flat} holds with this $\varepsilon$ for each of them and its own $t_i$, and
    \begin{equation}\label{basis}
        \sum_{i=1}^m |a_i|\le m2^{m+1}
        \left\|\sum_{i=1}^m a_i k_i\right\|
        \qquad(a_i\in\field).
    \end{equation}
    For their span $V$ there is a symmetric list $v_1,\ldots,v_N$ in $S_X$ with
    $$
        N\le N_m:=2(1+8m)^{2m}
    $$
    and a continuous odd map $p:S_V\to\operatorname{conv}\{v_1,\ldots,v_N\}$ such that
    \begin{equation}\label{pn}
        \operatorname{Re}k(p(k))>1-1/m\qquad (k\in S_V).
    \end{equation}
\end{lemma}

\begin{proof}
    Pass to a tail where all errors are at most $\varepsilon$.
    Having chosen $k_1,\ldots,k_i$, take a finite set $D\subset S_X$ such that
    $$
        \max_{v\in D}|u(v)|\ge 3\|u\|/4
        \qquad (u\in\spn\{k_1,\ldots,k_i\}).
    $$
    This is possible by compactness of the unit sphere of the span.
    By weak$^*$ convergence choose $k_{i+1}$ with $|k_{i+1}(v)|\le1/8$ on $D$.
    Then $\|u+a k_{i+1}\|\ge\|u\|/2$.
    Indeed use $D$ if $|a|\le2\|u\|$ and the triangle inequality otherwise.
    This proves independence and bounds every partial sum by $2^{m-1}$ times the norm of the full sum.
    Taking successive differences gives \eqref{basis}.

    A $1/(4m)$-net in $S_V$ of size at most $(1+8m)^{2m}$ exists by the disjoint ball volume estimate in real dimension at most $2m$.
    For each net point $u$ choose $v\in S_X$ with $\operatorname{Re}u(v)>1-1/(4m)$ and include both $v$ and $-v$ in the list.
    For $k\in S_V$ take $p(k)$ to be the weighted average of the $v_j$ with weights
    $$
        \max\{0,\operatorname{Re}k(v_j)-1+1/m\}.
    $$
    Their sum is positive by the net property, and symmetry gives oddness.
    Every term of positive weight satisfies the strict bound in \eqref{pn}.
\end{proof}

\begin{proposition}\label{incoming}
    If a separable transitive space $X$ fails the upper bound in \eqref{quadratic}, then for every $x\in S_X$ there is a residual set of $y\in S_X$ such that
    $$
        \|Q_F(I-L)|_E\|\ge1
        \qquad\big(L\in\clspan(\A(y,x)\cup\K(X))\big)
    $$
    for every finite-codimensional $E$ and finite-dimensional $F$.
\end{proposition}

\begin{proof}
    For every $m\ge2$ apply Lemma~\ref{block} with $\varepsilon=2^{-m^3}$.
    Suppress the index $m$ on the resulting objects $V,p,k_i,v_j$.
    Let $w_1,\ldots,w_s$ be the list of the $v_j$ with the $iv_j$ appended in the complex case, so $s\le2N_m$.
    Write $H_{ij}$ for the function in Lemma~\ref{line} with $k_i,t_i,\varepsilon,w_j$ and set
    $$
        H_m(z)=\sum_{i=1}^m\sum_{j=1}^s H_{ij}(z),\qquad
        U_m=\{z\ne0:H_m(z)<2^{-2m}\}.
    $$
    For $z\in U_m$ and $T\in\A(z/\|z\|,x)$, \eqref{control} gives
    $|k_i(Tv_j)|\le H_m(z)$ for each original $v_j$.
    In the complex case the two terms for $v_j$ and $iv_j$ control the real and imaginary parts.
    By \eqref{basis}, for all such $T$,
    \begin{equation}\label{simul}
        \sup_{k\in S_V}|k(Tp(k))|\le m2^{1-m}.
    \end{equation}

    We claim that every open ball with closure away from zero meets $U_m$ for all sufficiently large $m$.
    Fix such a ball with centre $z_0$ and radius $2d$.
    Let $\xi_1,\ldots,\xi_s$ be independent uniform variables on $[-d/s,d/s]$ and put
    $$
        Z=z_0+\sum_{j=1}^s\xi_jw_j.
    $$
    We have $r_0:=\|z_0\|-d\le\|Z\|\le\|z_0\|+d=:R$.
    For each $H_{ij}$ integrate first with respect to $\xi_j$.
    Since $t_i\le3$, the step $t_i\sqrt\varepsilon$ is at most one.
    By \eqref{average}, with $\ell=2d/s$,
    $$
        \mathbb E H_m(Z)\le C_{z_0,d}\,m s^2\,2^{-m^3/2}=o(2^{-2m}),
    $$
    where the last equality follows from the bound on $N_m$.
    This proves the claim regardless of linear dependencies among the $w_j$.

    Let $\pi(z)=z/\|z\|$ for $z\ne0$.
    This is an open map and $U_m$ is open.
    The preceding claim implies that
    $$
        \bigcap_{l\ge2}\ \bigcup_{m\ge l}\pi(U_m)
    $$
    is residual in $S_X$.
    Fix $y$ in this set.
    Along an unbounded sequence of $m$, \eqref{simul} holds for every $T\in\A(y,x)$.

    Fix $E,F$ as in the statement.
    Whenever $m>\dim F+\codim E$, the continuous odd map
    $$
        S_V\to F^*\oplus X/E,\qquad
        k\mapsto (k|_F,p(k)+E)
    $$
    has a zero by the Borsuk--Ulam theorem \cite[Satz~II]{Borsuk}.
    Indeed, the real dimension of $V$ exceeds that of the range space, and radial normalization gives an odd homeomorphism of its sphere with a Euclidean sphere.
    For this $k$ put $v=p(k)$.
    Then $v\in B_X\cap E$, $k$ annihilates $F$ and $\operatorname{Re}k(v)>1-1/m$.
    If $L=\sum_{j=1}^r a_jT_j$ with $T_j\in\A(y,x)$, then
    $$
        \|Q_F(I-L)|_E\|\ge \operatorname{Re}k(v-Lv)
        \ge 1-1/m-m2^{1-m}\sum_{j=1}^r|a_j|.
    $$
    Let $m$ tend to infinity along the chosen sequence.

    Finally, given $K\in\K(X)$ and $\eta>0$, enlarge $F$ to a finite-dimensional $F'$ with $\|Q_{F'}K\|<\eta$ by taking a finite net in $K(B_X)$.
    The bound with $F'$ for $L$ yields the bound $1-\eta$ with $F$ for $L+K$.
    Let $\eta$ decrease to zero and take the norm closure.
\end{proof}

\section{Reversing the direction of the contractions}

Two operations will be used to pass from a fixed target to a fixed source.
The first uses inversion in the isometry group.
The second uses adjoints once reflexivity is available.

\begin{lemma}\label{reverse}
    Let $X$ be separable and transitive and fix $x\in S_X$.
    If the conclusion of Proposition~\ref{incoming} holds for this $x$, then the conclusion of Theorem~\ref{generic} holds for $x$.
\end{lemma}

\begin{proof}
    Let $G$ have the strong operator topology.
    The two maps
    $$
        \alpha(U)=Ux,\qquad \beta(U)=U^{-1}x
    $$
    are continuous open surjections onto $S_X$ by Effros' theorem and continuity of inversion.
    The inverse image under $\beta$ of the residual set in Proposition~\ref{incoming} contains an intersection $\bigcap_n D_n$ of open dense sets in $G$.

    We verify that $\alpha(\bigcap_n D_n)$ contains a residual set.
    For every member $W$ of a countable open base for $G$, the set $\alpha(W\cap D_n)$ is open and dense in $\alpha(W)$.
    Hence $\alpha(W)\setminus\alpha(W\cap D_n)$ is nowhere dense in the sphere.
    Outside the union of these exceptions over $W,n$, every $D_n$ meets the fibre $\alpha^{-1}(y)$ in a relatively open dense set.
    The fibre is nonempty and closed in a Polish space, so it meets $\bigcap_n D_n$.

    For such a $y$ choose $U$ with $Ux=y$ and $U^{-1}x$ in the set of Proposition~\ref{incoming}.
    If $T\in\A(x,y)$, then
    $$
        U^{-1}TU\in\A(U^{-1}x,x).
    $$
    Conjugation preserves compactness and operator norm.
    Applying the proposition to $U^{-1}E,U^{-1}F$ proves \eqref{separation}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{generic}]
    If the upper estimate in \eqref{quadratic} fails, Proposition~\ref{incoming} and Lemma~\ref{reverse} apply.
    Suppose it holds with constant $C$.
    For $u,v\in X^*$, $z,h\in X$, the two supporting inequalities for $u\pm v$ at $z\pm h$ give
    $$
        q_*(u+v)+q_*(u-v)
        \ge 2\operatorname{Re}u(z)-2q(z)
             +2\operatorname{Re}v(h)-C\|h\|^2 .
    $$
    Taking the two suprema gives
    \begin{equation}\label{dualbound}
        \Delta_v q_*(u)\ge C^{-1}\|v\|^2 .
    \end{equation}
    In particular $X^*$ is uniformly convex, as is seen by taking $u$ and $v$ to be the half-sum and half-difference of two unit vectors.
    By the Milman--Pettis theorem $X^*$ and hence $X$ are reflexive.

    By Corollary~\ref{smooth}, $X^*$ is separable and transitive.
    It cannot satisfy an upper quadratic bound, since this together with \eqref{dualbound} and Lemma~\ref{Hilbert} would make $X^*$ and thus $X$ isomorphic to a Hilbert space.
    Apply Proposition~\ref{incoming} in $X^*$ with target $J(x)$.
    As $J$ is a homeomorphism of spheres, a residual set of $y\in S_X$ has $J(y)$ among the resulting source points.
    For all such $y$ we have
    $$
        T\in\A(x,y)\quad\Longrightarrow\quad
        T^*J(y)=J(x).
    $$
    The adjoint of a compact operator is compact.
    Hence for $L$ as in Theorem~\ref{generic} we may apply the proposition to $L^*$ with domain $F^\perp$ and range taken modulo $E^\perp$.
    Indeed $F^\perp$ has finite codimension, $E^\perp$ is finite-dimensional, and
    $$
        \|Q_F(I-L)|_E\|=
        \big\|Q_{E^\perp}(I-L^*)|_{F^\perp}\big\|
    $$
    by the isometric identifications $(X/F)^*=F^\perp$ and $E^*=X^*/E^\perp$.
    This proves \eqref{separation} in the remaining case.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
    Lemma~\ref{Hilbert} and Theorem~\ref{rank} give (i) $\Rightarrow$ (iii).
    In (iii) we have $\|I-T\|_{\ee}\le 1-\lambda$ for every chosen contraction, so (ii) follows.
    If (i) fails, take $E=X$, $F=\{0\}$ and $L=T+K$ in Theorem~\ref{generic}.
    For each fixed $x$, on a residual set of $y$ every $T\in\A(x,y)$ then satisfies $\|I-T\|_{\ee}\ge1$, contradicting (ii).
\end{proof}

One can also read Theorem~\ref{generic} as a distance dichotomy.
In the isomorphic case \eqref{formula} puts the identity itself in $\spn(\A(x,y)\cup\K(X))$ for every pair.
Otherwise, for every fixed source and a residual set of targets the distance is one, even after the restrictions and quotients in \eqref{separation}.
Whether the second alternative can occur for a separable transitive space is left open.

\end{document}